\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=25mm,includehead,headheight=15pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Eventual monotonicity of second-order geometric functionals under mean curvature flow},
 pdfauthor={Rui Wang and Yuyue Chen}}

\newcommand{\authorcontact}[2]{#1: \href{mailto:#2}{\texttt{#2}}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\E}{\mathcal E_\Phi}
\newcommand{\bg}{\bar g}
\newcommand{\bn}{\bar\nabla}
\newcommand{\bd}{\bar\Delta}
\newcommand{\tf}{\mathring A}
\newcommand{\norm}[1]{\lVert #1\rVert}
\title[Eventual monotonicity of second-order functionals]{Eventual monotonicity of second-order geometric functionals under mean curvature flow}
\author[R. Wang]{Rui Wang}
\author[Y. Chen]{Yuyue Chen}
\date{}
\begin{document}
\begin{abstract}
Eventual monotonicity of geometric quantities appears in various geometric flows, suggesting that it may reflect a more general feature of their asymptotic behavior. Motivated by this observation, we establish a general eventual monotonicity theorem for a class of natural local second-order geometric functionals along the mean curvature flow of closed strictly convex surfaces in Euclidean three-space, under the assumptions of scale invariance and real analyticity near round spheres. The direction of monotonicity is determined by the behavior of the functional near the spherical limit.
\end{abstract}
\maketitle
\section*{Introduction}

Huisken's convergence theorem~\cite{Huisken} describes the shape of a
smooth closed strictly convex surface in $\mathbb R^3$ as it contracts
under mean curvature flow. After translation and rescaling, the surface
converges smoothly to a round sphere. A continuous, rigid-motion-invariant and scale-invariant
curvature integral therefore approaches its spherical value. Must its
time derivative eventually have a fixed sign?
Chen and Wu~\cite{CW} proved eventual monotonicity of the Willmore deficit
$\int_{\Sigma_t} H^2\,d\mu-16\pi$, where $H=k_1+k_2$, and deduced that the
Hawking mass is eventually nondecreasing along the contracting flow.

The distinction between convergence and eventual monotonicity already
arises for a scalar function. For example, $e^{-s}(2+\sin 3s)$ tends to
zero from above, yet its derivative changes sign infinitely often.
To determine the direction of change of a curvature integral, we need
asymptotic information about its time derivative as well as its value.

Related questions of stability and convergence arise in several geometric
flows. Cabezas-Rivas and Sinestrari~\cite{CS} showed that suitable first-order
control near a geodesic sphere leads to eventual convexity and smooth
exponential convergence under volume-preserving mean curvature flow.
For the conformal Chern--Calabi flow in complex dimension $n\geq3$,
Chen, Ma and Sheng~\cite{CMS} obtained global existence and smooth convergence
under a uniform $L^p$ curvature bound with $p>n$.
D\'avila and Van Steirteghem~\cite{DV} established asymptotic stability of a
least-energy harmonic map from the plane to the two-sphere under small,
sufficiently decaying perturbations. Chow and Liao~\cite{CL} proved smooth
exponential convergence of the K\"ahler--Ricci flow to a Ricci-flat metric
when the real first Chern class vanishes on a compact K\"ahler manifold.
Dwivedi and Pindiprolu~\cite{DP} obtained exponential convergence for a
corrected coupled flow near a torsion-free coassociative pair with fixed
ambient cohomology class.

A related question asks which geometric properties emerge after a finite
time. Miura~\cite{Miura} proved asymptotic circularity for every immortal
solution in a class of area-preserving planar curvature flows.
Gao, Luo, Wei and Zhou~\cite{GLWZ} proved that weak inverse mean curvature
flow in hyperbolic space, starting from a smooth bounded domain with
connected exterior, becomes smooth and strictly mean convex in finite time.

For a natural second-order density, the issue is especially clear when
the second variation at the sphere vanishes. For instance, the integrals
\[
 D_r(\Sigma)=\int_\Sigma
 \frac{(k_1-k_2)^{2r}}{(k_1+k_2)^{2r-2}}\,d\mu_g,\qquad r=1,2,\ldots,
\]
all vanish on spheres. The first is the Willmore deficit by Gauss--Bonnet. For $r\ge2$,
the second variation vanishes, so the quadratic approximation to the
energy cannot determine the sign of its derivative.

Theorem~\ref{thm:main} treats natural second-order scalar densities
that are analytic near round spheres and whose integrals are invariant
under dilations. The proof first recovers pointwise homogeneity from
invariance of the integral. Near the sphere this gives a representation
in terms of the Gauss curvature $K$ and one dimensionless variable:
\[
 \mathcal E_\Phi(\Sigma)=\int_\Sigma K\phi(q)\,d\mu_g,\qquad
 q=\left(\frac{k_1-k_2}{k_1+k_2}\right)^2.
\]
If the flow is eventually spherical or $\phi$ is constant near zero,
the energy is eventually constant. In the nonspherical case, suppose
that $\phi$ is nonconstant near zero and write
$\phi(q)=\phi(0)+a_r q^r+O(q^{r+1})$ with $r\ge1$ and $a_r\ne0$.
Then the energy is eventually strictly decreasing when $a_r>0$
and eventually strictly increasing when $a_r<0$.

Section~2 proves the density reduction. Section~3 uses the leading
spherical harmonic in the rescaled flow~\cite{StrehlkeAsymp,StrehlkeUnique}
to obtain spatial and temporal asymptotics. Section~4 transfers both
estimates to $q$. Section~5 computes the leading term of the energy
derivative directly, so no differentiation of an uncontrolled remainder
is needed. Section~6 applies the result to $D_r$ and discusses the role
of analyticity.

\section{Definition and main result}
Let $F:\Sigma\to\R^3$ be a smooth embedding of a closed strictly convex surface. We write $g$ for the induced metric, $A$ for the second fundamental form with respect to the outward unit normal $\nu$, $H=k_1+k_2$ for the mean curvature, $K=k_1k_2$ for the Gaussian curvature, and $\tf=A-\frac12Hg$. The sign convention is such that the unit sphere has $H=2$. All closed strictly convex surfaces considered here are connected.
\begin{definition}[Natural second-order geometric functional]\label{def:natural}
A natural second-order geometric functional is a functional of the form
\begin{equation}\label{eq:energy}
\E(F):=\int_\Sigma\Phi(j^2F)\,d\mu_g,\qquad j^2F=(F,\partial F,\partial^2 F),
\end{equation}
where $\Phi$ is a smooth scalar function of the immersion jet on the strictly convex locus, with no additional background fields or dependence on the choice of parameter manifold. We require the density function itself to be natural under reparameterizations and invariant under Euclidean rigid motions: for every local diffeomorphism $\chi$ of parameter domains and every Euclidean isometry $I$,
\[
\Phi(j^2(F\circ\chi))=\Phi(j^2F)\circ\chi,\qquad
\Phi(j^2(I\circ F))=\Phi(j^2F).
\]
The outward normal is understood in the convex setting. We call the functional scale invariant if $\E(\lambda F)=\E(F)$ for every $\lambda>0$ and every smooth closed strictly convex embedding. Analyticity near the round-sphere jets means real analyticity in local jet coordinates on a neighborhood of these jets.
\end{definition}
\begin{theorem}[Eventual monotonicity of second-order geometric functionals]\label{thm:main}
Let $\E$ be a natural second-order geometric functional as in \eqref{eq:energy}. Assume that it is scale invariant and that $\Phi$ is real analytic in a neighborhood of the jets of round spheres. Then the following statements hold.

\textup{(i)} \textbf{Unnormalized mean curvature flow.} Let $\{\Sigma_t\}_{0\le t<T}$ be the smooth mean curvature flow starting from a smooth closed embedded strictly convex surface $\Sigma_0\subset\R^3$, where $T$ is the extinction time. Then there exists $t_0\in(0,T)$, depending on $\Sigma_0$ and $\Phi$, such that $t\mapsto\E(\Sigma_t)$ is monotone on $[t_0,T)$.

\textup{(ii)} \textbf{Huisken's area-preserving normalized mean curvature flow.} Let $\{\widetilde\Sigma_{\tilde t}\}_{\tilde t\ge0}$ be Huisken's area-preserving normalization of the above flow, after translating the extinction point to the origin. Then there exists $\widetilde T_0<\infty$, depending on $\Sigma_0$ and $\Phi$, such that $\tilde t\mapsto\E(\widetilde\Sigma_{\tilde t})$ is monotone on $[\widetilde T_0,\infty)$.
\end{theorem}
\begin{remark}
No direction of monotonicity is specified in Theorem~\ref{thm:main}, and no positivity assumption on the second variation is imposed. Local naturality of the scalar density is an explicit hypothesis; invariance merely of its integral under reparameterizations and rigid motions is not used as a substitute. Only scale invariance of the integral is assumed; pointwise scale homogeneity is proved below.
\end{remark}
\section{Reduction of natural second-order densities}
\subsection{Geometric representation}
\begin{lemma}[Principal-curvature representation]\label{lem:principal}
There exists a smooth symmetric function $f:(0,\infty)^2\to\R$ such that $\Phi(j^2F)=f(k_1,k_2)$ for every strictly convex immersion jet. If $\Phi$ is analytic near round-sphere jets, then $f$ is analytic near every $(a,a)$ with $a>0$.
\end{lemma}
\begin{proof}
Fix a point of a strictly convex surface. By a translation and rotation we may take the point to the origin, its tangent plane to be horizontal, and its outward normal to be $e_3$. By a local change of parameters, the surface is represented as a graph $F(x_1,x_2)=(x_1,x_2,w(x_1,x_2))$ with $w(0)=0$ and $Dw(0)=0$. The zero- and first-order jet variables are now fixed. At the origin the induced metric is the identity and the second fundamental form is $-D^2w(0)$. An orthogonal change of tangent coordinates, accompanied by the corresponding ambient rigid motion, diagonalizes this symmetric matrix. The resulting jet is determined by $k_1,k_2$. Interchanging the two principal directions does not change the scalar value. Hence evaluation on the canonical graph jet with $D^2w(0)=-\operatorname{diag}(k_1,k_2)$ defines a symmetric function $f$ with the stated representation. This canonical jet depends analytically on $(k_1,k_2)$, which proves the smoothness and analyticity assertions.
\end{proof}
\subsection{Variational rigidity}
\begin{lemma}[Local Euler--Lagrange identity]\label{lem:EL}
Let $b:(0,\infty)^2\to\R$ be smooth and symmetric and suppose
\begin{equation}\label{eq:null}
\int_\Sigma b(k_1,k_2)\,d\mu_g=0
\end{equation}
for every smooth closed embedded strictly convex surface in $\R^3$. Let $w$ describe a local graph patch of such a surface on which the principal curvatures are distinct. With $p=Dw$, $r=D^2w$, and
\[
L(p,r)=\sqrt{1+|p|^2}\,b(k_1(p,r),k_2(p,r)),
\]
the local Euler--Lagrange identity is
\begin{equation}\label{eq:EL}
-\sum_i\partial_i L_{p_i}+\sum_{i\le j}\partial_i\partial_j L_{r_{ij}}=0.
\end{equation}
Here $r_{11},r_{12},r_{22}$ are independent Hessian coordinates, with $r_{12}=\partial_1\partial_2w$.
\end{lemma}
\begin{proof}
The curvature eigenvalues can be labeled smoothly on a sufficiently small patch with distinct principal curvatures. The graph integrand is therefore smooth there. For $\eta\in C_c^\infty$ of the patch, replacing $w$ by $w+\epsilon\eta$ preserves strict convexity and embeddedness for sufficiently small $|\epsilon|$, with the surface unchanged outside the patch. Equation~\eqref{eq:null} implies that the first variation is zero. Differentiating the local integral gives
\[
0=\int\left(\sum_i L_{p_i}\partial_i\eta+\sum_{i\le j}L_{r_{ij}}\partial_i\partial_j\eta\right)dx.
\]
Integration by parts once in the first term and twice in the second gives the integral of the left side of \eqref{eq:EL} against $\eta$. The fundamental lemma of the calculus of variations yields the pointwise identity.
\end{proof}
\begin{lemma}[Fourth-jet coefficient extraction]\label{lem:fourthjet}
Under the hypotheses of Lemma~\ref{lem:EL}, one has $b_{11}(a_1,a_2)=b_{22}(a_1,a_2)=0$ for every distinct positive pair $a_1,a_2$.
\end{lemma}
\begin{proof}
A suitably chosen ellipsoid has a point with outward normal $e_3$ and principal curvatures $a_1,a_2$: at the top of an ellipsoid with semiaxes $\alpha,\beta,c$, the principal curvatures are $c/\alpha^2$ and $c/\beta^2$. Choose $c>0$, $\alpha=\sqrt{c/a_1}$ and $\beta=\sqrt{c/a_2}$. Translate this point to the origin and write the local graph as $w$, so that $Dw(0)=0$ and $D^2w(0)=-\operatorname{diag}(a_1,a_2)$. In particular $L(0,r)=b(\operatorname{eig}(-r))$.

Choose a smooth cutoff $\zeta$ supported in the patch and identically one near the origin. For sufficiently small nonzero $\epsilon$, set $w_\epsilon=w+\epsilon\zeta(x)x_1^4/24$. The two graphs have the same jets through order three at the origin; their fourth jets differ only in $\partial_1^4w_\epsilon(0)=\partial_1^4w(0)+\epsilon$. Both satisfy \eqref{eq:EL} by Lemma~\ref{lem:EL}. In the expansion of $\partial_i\partial_j L_{r_{ij}}$, the terms containing fourth derivatives of $w$ are exactly
\[
\sum_{a\le b} L_{r_{ij}r_{ab}}\partial_i\partial_j\partial_a\partial_b w.
\]
All remaining terms depend only on jets through order three, as does $\partial_i L_{p_i}$. Subtracting the two identities at the origin thus gives $\epsilon L_{r_{11}r_{11}}(0,D^2w(0))=0$. Along the diagonal Hessian line, varying $r_{11}$ changes the corresponding eigenvalue of $-r$ by the negative of that increment. Differentiating twice gives $L_{r_{11}r_{11}}=b_{11}(a_1,a_2)$. The perturbation $\epsilon\zeta(x)x_2^4/24$ gives the other equality.
\end{proof}
\begin{lemma}[Separately affine rigidity]\label{lem:affine}
If a smooth symmetric function $b:(0,\infty)^2\to\R$ satisfies $b_{11}=b_{22}=0$ off the diagonal and satisfies \eqref{eq:null} on all round spheres, then $b\equiv0$.
\end{lemma}
\begin{proof}
Continuity extends both derivative identities to the diagonal. From $b_{11}=0$ we have $b(x,y)=a(y)x+d(y)$, with smooth $a,d$ (for instance, recover them from the values at $x=1,2$). The equation $b_{22}=0$ at $x=1,2$ implies $a''=d''=0$. Consequently symmetry gives $b(x,y)=c_2xy+c_1(x+y)+c_0$. On a sphere of radius $R>0$, \eqref{eq:null} becomes
\[
0=4\pi R^2 b(R^{-1},R^{-1})=4\pi(c_2+2c_1R+c_0R^2).
\]
The polynomial vanishes on $(0,\infty)$, so all coefficients vanish.
\end{proof}
\begin{lemma}[A null-integral rigidity lemma]\label{lem:null}
Let $b:(0,\infty)^2\to\R$ be smooth and symmetric. If \eqref{eq:null} holds for every smooth closed embedded strictly convex surface in $\R^3$, then $b\equiv0$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:fourthjet} to every distinct positive pair, and then Lemma~\ref{lem:affine} using the round spheres among the test surfaces.
\end{proof}
\subsection{Homogeneity and analytic reduction}
\begin{lemma}[Pointwise scale homogeneity]\label{lem:homog}
Under the hypotheses of Theorem~\ref{thm:main}, the function $f$ from Lemma~\ref{lem:principal} is positively homogeneous of degree two.
\end{lemma}
\begin{proof}
For fixed $\lambda>0$, scaling changes principal curvatures by $\lambda^{-1}$ and area by $\lambda^2$. Hence scale invariance implies
\[
\int_\Sigma[\lambda^2 f(k_1/\lambda,k_2/\lambda)-f(k_1,k_2)]\,d\mu_g=0
\]
for every admissible surface. Apply Lemma~\ref{lem:null} to the smooth symmetric bracketed density to obtain $\lambda^2 f(x/\lambda,y/\lambda)=f(x,y)$. Replacing $(x,y)$ by $(\lambda x,\lambda y)$ proves the assertion.
\end{proof}
\begin{proposition}[Reduction to one variable]\label{prop:reduction}
Under the hypotheses of Theorem~\ref{thm:main}, there exists a real analytic function $\phi$ on a neighborhood of zero such that, whenever a strictly convex surface satisfies $q=(k_1-k_2)^2/H^2$ sufficiently small everywhere,
\begin{equation}\label{eq:reduced}
\E(\Sigma)=\int_\Sigma K\phi(q)\,d\mu_g.
\end{equation}
\end{proposition}
\begin{proof}
Set $h=(k_1+k_2)/2>0$, $z=(k_1-k_2)/(k_1+k_2)\in(-1,1)$. Then $k_1=h(1+z)$, $k_2=h(1-z)$, $q=z^2$ and $K=h^2(1-z^2)$. Lemma~\ref{lem:homog} gives $f(k_1,k_2)=h^2 f(1+z,1-z)$. The function $\psi(z)=f(1+z,1-z)/(1-z^2)$ is even and analytic near zero by Lemma~\ref{lem:principal}. Write its convergent Taylor series as $\sum_{m\ge0}c_{2m}z^{2m}$. The series $\phi(q)=\sum_{m\ge0}c_{2m}q^m$ converges for $|q|$ smaller than the square of a positive convergence radius of $\psi$. Thus $\psi(z)=\phi(z^2)$ near zero, yielding $f(k_1,k_2)=K\phi(q)$ and \eqref{eq:reduced}.
\end{proof}
\section{Leading asymptotics of the rescaled flow}
\subsection{Normalization and radial geometry}
\begin{lemma}[Rescaling and radial graph equation]\label{lem:rescale}
For the flow of Theorem~\ref{thm:main}, let $p$ be its extinction point and set
\begin{equation}\label{eq:rescale}
s=-\log(T-t),\qquad \Gamma_s=\frac{\Sigma_t-p}{\sqrt{4(T-t)}}.
\end{equation}
For sufficiently large $s$, $\Gamma_s$ is a radial graph $F_s(\omega)=(1+u(\omega,s))\omega$ over $\Sph$, with $u\to0$ smoothly. Its equation is
\begin{equation}\label{eq:radialPDE}
u_s=-\frac{H(u)}{4\langle\omega,\nu(u)\rangle}+\frac{1+u}{2}.
\end{equation}
\end{lemma}
\begin{proof}
Huisken's convergence theorem \cite{Huisken} gives extinction at $p$ and smooth convergence of the rescaled surfaces to the unit sphere. Smooth convergence of embedded surfaces gives the indicated radial graph for large $s$, using radial projection, which is a diffeomorphism near the round sphere. Since $dt/ds=T-t$, differentiation of \eqref{eq:rescale} gives normal velocity $-H/4+\langle F_s,\nu\rangle/2$: the unnormalized curvature is the rescaled curvature divided by $\sqrt{4(T-t)}$. In radial coordinates the normal component of the velocity is $u_s\langle\omega,\nu\rangle$, while $\langle F_s,\nu\rangle=(1+u)\langle\omega,\nu\rangle$. The inner product is positive near the sphere, and division gives \eqref{eq:radialPDE}.
\end{proof}

\begin{lemma}[Radial graph formulas and linearization]\label{lem:radial}
Write $r=1+u$, $r_i=\bn_i r$, $r_{ij}=\bn_i\bn_j r$, where $\bg,\bn,\bd$ denote the standard geometry of $\Sph$. The induced metric and second fundamental form are
\begin{equation}\label{eq:graph}
g_{ij}=r^2\bg_{ij}+r_i r_j,\qquad
A_{ij}=\frac{r^2\bg_{ij}+2r_i r_j-r r_{ij}}{\sqrt{r^2+|\bn r|_{\bg}^2}}.
\end{equation}
For $k=0,2$ and $u$ sufficiently small in $C^{k+2}$,
\begin{align*}
g&=\bg+2u\bg+O_{C^k}(\norm{u}_{C^{k+2}}^2),\\
A&=\bg+u\bg-\bn^2u+O_{C^k}(\norm{u}_{C^{k+2}}^2),\\
H&=2-(\bd+2)u+O_{C^k}(\norm{u}_{C^{k+2}}^2),\\
\tf&=-(\bn^2u)^\circ_{\bg}+O_{C^k}(\norm{u}_{C^{k+2}}^2),\\
\langle\omega,\nu(u)\rangle&=1+O_{C^k}(\norm{u}_{C^{k+2}}^2).
\end{align*}
All tensor norms use the fixed round geometry.
\end{lemma}
\begin{proof}
The graph derivatives are $F_i=r_i\omega+r\partial_i\omega$, giving the metric. The outward normal is $(r\omega-\bn r)/\sqrt{r^2+|\bn r|^2}$. The ambient second derivative, with the round connection subtracted, is $(r_{ij}-r\bg_{ij})\omega+r_i\partial_j\omega+r_j\partial_i\omega$. Taking its negative inner product with the normal gives \eqref{eq:graph}. In particular $\langle\omega,\nu\rangle=r/\sqrt{r^2+|\bn r|^2}$.

The displayed expressions, metric inversion and trace are smooth functions of the two-jet on an open set with positive denominators. On a compact sphere, the induced maps $C^{k+2}\to C^k$ are smooth near zero: in a finite atlas this follows from the product and chain rules in $C^k$ and smooth composition on a compact range of jet values. Taylor expansion at zero has quadratic remainder bounded in $C^k$ by $C\norm{u}_{C^{k+2}}^2$, since the second derivatives of these maps are locally bounded. Expanding \eqref{eq:graph} gives the first two identities; the inverse metric is $\bg^{-1}-2u\bg^{-1}$ to first order. Contracting with $A$ gives $H=2-\bd u-2u$ to first order. Subtracting $Hg/2$ gives the stated trace-free part. The normal inner product has vanishing first variation, giving the last estimate.
\end{proof}

\begin{lemma}[Linearized rescaled evolution]\label{lem:linear}
For the graph in Lemma~\ref{lem:rescale},
\begin{equation}\label{eq:linear}
u_s=Lu+N(u),\qquad L=\tfrac14\bd+1,\qquad \norm{N(u)}_{C^2}\le C\norm{u}_{C^4}^2
\end{equation}
for all sufficiently large $s$.
\end{lemma}
\begin{proof}
Substitute the $k=2$ expansions of Lemma~\ref{lem:radial} into \eqref{eq:radialPDE}. The reciprocal normal inner product is $1+O_{C^2}(\norm{u}_{C^4}^2)$ by the smooth reciprocal map near the constant one. The constant terms cancel and the linear terms are $\frac14(\bd+2)u+u/2=Lu$. The remaining terms satisfy the asserted bound by the $C^2$ product estimate.
\end{proof}

\subsection{Spectral and temporal asymptotics}
\begin{lemma}[Spatial leading asymptotics]\label{lem:spatial}
Either $\Gamma_s$ is a round sphere for all sufficiently large $s$, or there exist $l\ge2$ and a nonzero real spherical harmonic $Y\in\mathcal H_l$ such that, with $\lambda_l=l(l+1)$ and $\mu=\lambda_l/4-1>0$,
\begin{equation}\label{eq:spatial}
u=e^{-\mu s}Y+o_{C^4}(e^{-\mu s}).
\end{equation}
Here $o_{C^k}(a(s))$ denotes a remainder whose $C^k$ norm divided by $a(s)$ tends to zero.
\end{lemma}
\begin{proof}
For large $s$, the surfaces $2\Gamma_s=(T-t)^{-1/2}(\Sigma_t-p)$
are normal graphs over the sphere $S^2_2$ of radius two. Denote the
graph height by $v$, so that $v(2\omega,s)=2u(\omega,s)$.
Fix an integer $m>5$. Smooth convergence gives $v\to0$ in $H^m(S^2_2)$.
We may translate the time origin so that the graph is defined for all
$s\ge0$; this changes the leading coefficient by a positive constant.

If $v$ vanishes identically on this time interval, the first alternative
holds. Otherwise, the unique continuation result
\cite[Theorem~2.2]{StrehlkeUnique} rules out superexponential decay.
We give the leading-mode argument explicitly, following
\cite[Theorem~2.1 and the proof of Lemma~4.2]{StrehlkeAsymp}.

Write $\mu_j=j(j+1)/4-1$ and let $\alpha$ be the supremum of the
numbers $\sigma>0$ for which $\norm{v(s)}_{H^m}=O(e^{-\sigma s})$.
Huisken's exponential convergence gives $\alpha>0$, and the preceding
unique continuation result gives $\alpha<\infty$. Choose
$\alpha/2<\sigma<\alpha$. The rescaled equation on $S^2_2$ reads
\[
 v_s=(\Delta_{S^2_2}+1)v+f(s),\qquad
 \norm{f(s)}_{H^m}=O(e^{-2\sigma s}).
\]
Indeed, take $\sigma<\sigma'<\alpha$ and choose $M>m+2$ so large that
$\sigma'(M-m-2)/(M-m)>\sigma$. Interpolation between the decay in $H^m$
and uniform boundedness in $H^M$ gives $\norm{v}_{H^{m+2}}=O(e^{-\sigma s})$.
The nonlinear term is quadratic at the origin as a smooth map
$H^{m+2}\to H^m$ by the radial graph formulas and the Sobolev algebra
property, which proves the estimate.

Let $\Pi_j$ denote projection onto the harmonics of degree $j$.
For $\mu_j<2\sigma$, integrating
$(e^{\mu_j s}\Pi_jv)'=e^{\mu_j s}\Pi_j f$ gives
\[
 \Pi_j v(s)=e^{-\mu_j s}P_j+O_{H^m}(e^{-2\sigma s}).
\]
For the complementary projection $\Pi_+$ onto $\mu_j\ge2\sigma$, the
linear semigroup has norm at most $e^{-2\sigma s}$ in the spectral
$H^m$ norm. Variation of constants therefore gives
\[
 \norm{\Pi_+v(s)}_{H^m}
 \le e^{-2\sigma s}\norm{v(0)}_{H^m}
 + C\int_0^s e^{-2\sigma(s-\tau)}e^{-2\sigma\tau}\,d\tau
 = O((1+s)e^{-2\sigma s}).
\]
If all the finitely many $P_j$ vanished, this would give decay at
every rate strictly between $\alpha$ and $2\sigma$, contradicting
the definition of $\alpha$. Take the least $l$ with $P_l\ne0$.
Since $v\to0$, we have $\mu_l>0$ and hence $l\ge2$. The strict
increase of $\mu_j$ now gives
$v=e^{-\mu_l s}P_l+o_{H^m}(e^{-\mu_l s})$.
Dividing the graph height by two and undoing the time translation
gives a nonzero real harmonic $Y$ of degree $l$ on the unit sphere.
The embedding $H^m(\Sph)\hookrightarrow C^4(\Sph)$ gives
\eqref{eq:spatial} with $\mu=\mu_l$.
\end{proof}
\begin{lemma}[Temporal leading asymptotics]\label{lem:temporal}
In the nonspherical alternative of Lemma~\ref{lem:spatial},
\begin{equation}\label{eq:temporal}
u_s=-\mu e^{-\mu s}Y+o_{C^2}(e^{-\mu s}).
\end{equation}
\end{lemma}
\begin{proof}
Set $a=e^{-\mu s}$ and write $u=aY+\rho$ with $\norm{\rho}_{C^4}=o(a)$. The operator $L:C^4\to C^2$ is bounded and $LY=-\mu Y$. By Lemma~\ref{lem:linear},
\[
u_s+\mu aY=L\rho+N(u),\qquad
\norm{L\rho}_{C^2}=o(a),\quad \norm{N(u)}_{C^2}=O(a^2)=o(a).
\]
This proves \eqref{eq:temporal} without differentiating the spatial little-$o$ remainder.
\end{proof}
\section{Asymptotics of the normalized curvature defect}
Define on the unit-sphere radial graph, pulling all fields back to $\Sph$,
\[
q(u)=\frac{2|\tf(u)|_{g(u)}^2}{H(u)^2},\qquad
w(u)=K(u)J(u),\qquad d\mu_{g(u)}=J(u)d\omega.
\]
The identity $2|\tf|_g^2=(k_1-k_2)^2$ identifies this $q$ with that in Proposition~\ref{prop:reduction}.
\subsection{Geometric input}
\begin{lemma}[Curvature-defect map and its quadratic term]\label{lem:quadratic}
The maps $q,w$ from a neighborhood of zero in $C^2(\Sph)$ to $C^0(\Sph)$ are smooth. At zero, $w(0)=1$, $q(0)=0$, $Dq(0)=0$, and the quadratic Taylor term of $q$ is
\begin{equation}\label{eq:Q}
Q(v):=\tfrac12 D^2q(0)[v,v]=\tfrac12 |(\bn^2 v)^\circ_{\bg}|_{\bg}^2.
\end{equation}
\end{lemma}
\begin{proof}
The formulas of Lemma~\ref{lem:radial} express the metric and curvature in terms of the two-jet. Moreover $K=\det(g^{-1}A)$ and $J=\sqrt{\det(g)/\det(\bg)}$. These functions are smooth near the round jet with strictly positive denominators; smoothness of the maps follows by the same compact-range composition argument as in Lemma~\ref{lem:radial}. At the round sphere $H=2$, $\tf=0$, $K=J=1$. Since $D\tf(0)[v]=-(\bn^2v)^\circ_{\bg}$, differentiating the squared norm shows that its first derivative vanishes and its second derivative on $(v,v)$ is $2|(\bn^2v)^\circ_{\bg}|_{\bg}^2$. Derivatives of the metric in the contraction and of $H^{-2}$ do not contribute at quadratic order because the factors of $\tf$ vanish at zero. Multiplying by $2/H(0)^2=1/2$ gives \eqref{eq:Q}.
\end{proof}

\begin{lemma}[Nonvanishing of the leading profile]\label{lem:nonzero}
For the harmonic $Y$ of Lemma~\ref{lem:spatial}, define $B=Q(Y)$. Then $B\ge0$, $B\not\equiv0$, and
\begin{equation}\label{eq:bochner}
\int_{\Sph}|(\bn^2Y)^\circ_{\bg}|^2\,d\omega
=\tfrac12\lambda_l(\lambda_l-2)\norm{Y}_{L^2}^2>0.
\end{equation}
\end{lemma}
\begin{proof}
On the unit sphere $\operatorname{Ric}=\bg$. Integrating the Bochner identity and using integration by parts gives
\[
\int_{\Sph}|\bn^2Y|^2\,d\omega
=\int_{\Sph}(\bd Y)^2\,d\omega-\int_{\Sph}|\bn Y|^2\,d\omega.
\]
Since $-\bd Y=\lambda_lY$, integration by parts gives $\int|\bn Y|^2=\lambda_l\norm{Y}_{L^2}^2$. In dimension two, the squared norm of the trace part of the Hessian is $(\bd Y)^2/2$. Subtracting its integral yields \eqref{eq:bochner}. Since $l\ge2$ and $Y\ne0$, the integral is positive, and the definition of $Q$ gives the assertions.
\end{proof}
\subsection{Analytic input and assembly}

\begin{lemma}[Taylor remainder and derivative bounds]\label{lem:taylor}
There is a neighborhood of zero in $C^2(\Sph)$ on which $q(u)=Q(u)+R(u)$, with
\begin{equation}\label{eq:remainder}
\norm{R(u)}_{C^0}\le C\norm{u}_{C^2}^3,\qquad
\norm{DR(u)[v]}_{C^0}\le C\norm{u}_{C^2}^2\norm{v}_{C^2}.
\end{equation}
On a possibly smaller neighborhood,
\[
\norm{w(u)-1}_{C^0}\le C\norm{u}_{C^2},\qquad
\norm{Dw(u)[v]}_{C^0}\le C\norm{v}_{C^2}.
\]
\end{lemma}
\begin{proof}
Let $X=C^2(\Sph)$ and $Z=C^0(\Sph)$. By Lemma~\ref{lem:quadratic}, $q:X\to Z$ is smooth near zero with vanishing constant and linear terms. On a sufficiently small ball, $D^3q$ is bounded by continuity at zero. Taylor's integral formula gives
\[
R(u)=\tfrac12\int_0^1(1-t)^2 D^3q(tu)[u,u,u] \,dt.
\]
Applying the first-order Taylor expansion with integral remainder to the map $Dq:X\to\mathcal L(X,Z)$ gives
\[
DR(u)[v]=\int_0^1(1-t)D^3q(tu)[u,u,v] \,dt,
\]
where symmetry of the second derivative gives $DQ(u)[v]=D^2q(0)[u,v]$. These are Bochner integrals of continuous Banach-valued functions. Taking norms proves \eqref{eq:remainder}. The bounds for $w$ follow from $w(0)=1$, local boundedness of $Dw$, and integrating $Dw(tu)[u]$ along the line segment.
\end{proof}
\begin{lemma}[Propagation of the leading curvature-defect profile]\label{lem:propagate}
In the nonspherical alternative, with $B=Q(Y)$, the expansions
\begin{align}\label{eq:defect}
q&=e^{-2\mu s}B+o_{C^0}(e^{-2\mu s}),& q_s&=-2\mu e^{-2\mu s}B+o_{C^0}(e^{-2\mu s}),\\
w&=1+O_{C^0}(e^{-\mu s}),&w_s&=O_{C^0}(e^{-\mu s})\label{eq:weight}
\end{align}
hold as $s\to\infty$.
\end{lemma}
\begin{proof}
Put $a=e^{-\mu s}$. Lemmas~\ref{lem:spatial} and \ref{lem:temporal} give $u/a\to Y$ and $u_s/a\to-\mu Y$ in $C^2$. In particular both $u$ and $u_s$ have $C^2$ norm $O(a)$. By homogeneity and continuity of $Q$,
\[
\frac{q(u)}{a^2}=Q(u/a)+\frac{R(u)}{a^2}\longrightarrow Q(Y)
\]
in $C^0$, using Lemma~\ref{lem:taylor}. By the chain rule and the linearity of $DQ(u)$ in $u$,
\[
\frac{q_s}{a^2}=DQ(u/a)[u_s/a]+\frac{DR(u)[u_s]}{a^2}
\longrightarrow -\mu DQ(Y)[Y]=-2\mu Q(Y).
\]
Indeed, the last remainder is $O(a)$ and the bilinear map associated with $Q$ is continuous. The estimates for $w$ and $w_s=Dw(u)[u_s]$ follow directly from Lemma~\ref{lem:taylor}.
\end{proof}
\begin{proposition}[Leading curvature-defect profile]\label{prop:profile}
In the nonspherical alternative of Lemma~\ref{lem:spatial}, the continuous function
\[B=\tfrac12|(\bn^2Y)^\circ_{\bg}|^2\]
is nonnegative and not identically zero. The expansions \eqref{eq:defect}--\eqref{eq:weight} hold uniformly on $\Sph$.
\end{proposition}
\begin{proof}
Combine Lemma~\ref{lem:nonzero} with Lemma~\ref{lem:propagate}.
\end{proof}
\section{Proof of the main theorem}
\begin{lemma}[Energy identity near the sphere]\label{lem:energy}
For sufficiently large $s$,
\begin{equation}\label{eq:energyidentity}
\E(\Gamma_s)-4\pi\phi(0)=\int_{\Sph}w(s)[\phi(q(s))-\phi(0)]\,d\omega.
\end{equation}
\end{lemma}
\begin{proof}
Smooth convergence gives uniform smallness of $q$, so Proposition~\ref{prop:reduction} applies. Pulling back the reduced integral by the radial graph gives $\int_{\Sph} w\phi(q)\,d\omega$. Since the graph has the topology of a sphere, Gauss--Bonnet gives $\int_{\Sph}w\,d\omega=4\pi$. Subtracting the constant term yields \eqref{eq:energyidentity}.
\end{proof}

\begin{lemma}[Leading energy and derivative]\label{lem:energyderiv}
Suppose the flow is in the nonspherical alternative and $\phi$ is not constant near zero. Let $r\ge1$ be the first index with $a_r=\phi^{(r)}(0)/r!\ne0$ and set $I_r=\int_{\Sph}B^r\,d\omega$. Then $I_r>0$ and
\begin{align}
\E(\Gamma_s)-4\pi\phi(0)&=a_r I_r e^{-2r\mu s}+o(e^{-2r\mu s}),\label{eq:energyexp}\\
\frac{d}{ds}\E(\Gamma_s)&=-2r\mu a_r I_r e^{-2r\mu s}+o(e^{-2r\mu s}).\label{eq:derivexp}
\end{align}
\end{lemma}
\begin{proof}
Analyticity gives
\[
\phi(q)-\phi(0)=a_rq^r+O(q^{r+1}),\qquad
\phi'(q)=ra_rq^{r-1}+O(q^r).
\]
The continuous nonnegative profile $B$ is positive on some nonempty open subset of the sphere by Proposition~\ref{prop:profile}; hence $I_r>0$. Write $a=e^{-\mu s}$. Then $q/a^2\to B$ uniformly and $w\to1$. Dividing \eqref{eq:energyidentity} by $a^{2r}$ and passing to the uniform limit gives \eqref{eq:energyexp}, using the finite area of $\Sph$.

The graph and the integrand are smooth in time; on each compact time neighborhood the integrand and its derivative are continuous on the compact sphere. Differentiation under the integral in \eqref{eq:energyidentity} gives
\begin{equation}\label{eq:diffintegral}
\frac{d}{ds}\E(\Gamma_s)=\int_{\Sph}w_s[\phi(q)-\phi(0)]\,d\omega+\int_{\Sph}w\phi'(q)q_s\,d\omega.
\end{equation}
The first integral is $O(a^{2r+1})=o(a^{2r})$. For the second, Proposition~\ref{prop:profile} yields the uniform limit
\[
a^{-2r}w\phi'(q)q_s
=w\bigl[ra_r(q/a^2)^{r-1}+O(a^2)\bigr](q_s/a^2)
\longrightarrow-2r\mu a_r B^r.
\]
This includes $r=1$, with zeroth power equal to one, and requires no division by $B$ or $q$. Integrating proves \eqref{eq:derivexp}. In particular the derivative estimate was not obtained by formally differentiating \eqref{eq:energyexp}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If the flow is eventually spherical, $q=0$ for large $s$ and Lemma~\ref{lem:energy} makes the energy eventually constant. The same conclusion holds if $\phi$ is constant near zero. Otherwise Lemma~\ref{lem:energyderiv} applies, and $\mu>0$, $r\ge1$, $I_r>0$, $a_r\ne0$ show that the derivative has a fixed nonzero sign for all sufficiently large $s$. The rescaled energy is thus eventually monotone.

By translation and scale invariance, $\E(\Sigma_t)=\E(\Gamma_{s(t)})$. Since $ds/dt=(T-t)^{-1}>0$, the monotonicity transfers to the unnormalized flow, proving (i). For the area-preserving normalization, write $\widetilde\Sigma_{\tilde t}=\psi(t)(\Sigma_t-p)$ with $\psi(t)>0$ and $\tilde t(t)=\int_0^t\psi(\xi)^2\,d\xi$. Huisken's normalization gives $\tilde t(t)\to\infty$ as $t\to T$. Scale and translation invariance yield $\E(\widetilde\Sigma_{\tilde t(t)})=\E(\Sigma_t)$, and $d\tilde t/dt=\psi(t)^2>0$. Hence monotonicity transfers to $[\widetilde T_0,\infty)$ with $\widetilde T_0=\tilde t(t_0)$, proving (ii).
\end{proof}

\begin{corollary}[Classification by the first nonzero Taylor coefficient]\label{cor:classification}
For a flow in the nonspherical alternative, let $\phi$ be the analytic density in \eqref{eq:reduced}. If the first nonconstant Taylor coefficient of $\phi$ at zero is positive (respectively negative), the functional is eventually strictly decreasing (respectively strictly increasing). If $\phi$ is constant near zero, the functional is eventually constant.
\end{corollary}
\begin{proof}
This follows from \eqref{eq:derivexp}, Lemma~\ref{lem:energy} and the increasing time changes used in the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{Examples and scope}
\begin{corollary}[Willmore energy and higher-order degeneracies]\label{cor:examples}
For every positive integer $r$, the scale-invariant second-order functional
\[
D_r(\Sigma)=\int_\Sigma\frac{(k_1-k_2)^{2r}}{H^{2r-2}}\,d\mu_g
\]
is eventually nonincreasing along both flows in Theorem~\ref{thm:main}. In the nonspherical alternative the decrease is eventually strict. In particular the Willmore energy $W(\Sigma)=\int_\Sigma H^2\,d\mu_g$ is eventually nonincreasing.
\end{corollary}
\begin{proof}
Since $H^2=4K/(1-q)$, the reduced function for $D_r$ is $\phi(q)=4q^r/(1-q)$. Its first nonconstant Taylor coefficient is positive. The case $r=1$ gives $D_1=W-16\pi$ by Gauss--Bonnet. The conclusion follows from Corollary~\ref{cor:classification} and the spherical case of the theorem.
\end{proof}
\begin{remark}[Degenerate second variations]
For $r\ge2$, the functional $D_r$ vanishes to order at least $2r$ in the radial graph perturbation of the sphere. Its second variation at the sphere is therefore zero, yet eventual monotonicity holds. This illustrates why coercivity of the second variation is not necessary in the present class.
\end{remark}
\begin{remark}[Scope of the result]
The proof also works if analyticity of $\phi$ is replaced by the existence of a first nonzero derivative of finite positive order at zero (or constancy near zero), for a smooth reduced density. It does not settle arbitrary smooth densities flat at zero. Nor does it establish a representation theorem for arbitrary jet integrands whose integrals, but not their scalar densities, are invariant under reparameterizations and rigid motions. Extension to that broader formulation and to higher-order jet functionals is a separate question. 
\end{remark}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\authorcontact{Rui Wang}{897519511@qq.com}\\[3pt]
\authorcontact{Yuyue Chen}{yuyuechen@student.usm.my}
\end{minipage}
\end{document}